\pdftrailerid{}
\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype,xcolor}
\usepackage{hyperref}
\definecolor{ink}{RGB}{23,71,101}
\hypersetup{colorlinks,allcolors=ink,pdfauthor={Abhimanyu Banerjee},pdfcreator={},pdfproducer={},
pdftitle={A faithful five-chromatic unit-distance graph on 418 points}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\G}{G_{418}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-1cm}\bfseries A faithful five-chromatic unit-distance\\graph on 418 points}
\author{Abhimanyu Banerjee\\[3pt]
\small\href{mailto:abhimanyusid@gmail.com}{\texttt{abhimanyusid@gmail.com}}}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a five-chromatic unit-distance graph in the Euclidean plane
on 418 vertices, the smallest known to us as of 28 December 2026.
This improves on Joshua Wicoff's 439-vertex construction by 21 vertices.
The graph contains all 2,072 unit pairs among the points. Exact arithmetic
in the 21st cyclotomic field verifies every pairwise distance test.
A branching certificate rules out four colors, and explicit colorings
show that deleting any vertex reduces the chromatic number to four.
We also exhibit a four-colorable additive subgroup containing 411 of
the points.
\end{abstract}

\section{How few points force a fifth color?}
Color the plane so that two points exactly one unit apart always receive
different colors. The Hadwiger--Nelson problem asks how many colors are needed. In 2018, de Grey~\cite{grey}
showed that four cannot suffice. His proof gave 1,581 points on which
every four-coloring fails. This raises a finite question. How small can
such an obstruction be?

For a finite set $P$ in the plane, join two points if and only if they
are one unit apart. The resulting graph $G(P)$ is called \emph{faithful}
because it includes every unit pair. Write $n_5$ for the smallest size
of a set $P$ with $\chi(G(P))=5$.

One way to find a smaller example is to ask which points a proof actually
uses. Heule~\cite{heule} shortened logical proofs that four colors fail
and obtained several 553-vertex graphs. Parts~\cite{parts} developed a
general method for shrinking a graph while preserving a chosen property,
reaching 509 vertices. The choice of starting configuration also matters.
Heule and Przybocki~\cite{hp} started with two seven-pointed stars, grew
a larger graph, and extracted a 449-vertex example.

Wicoff~\cite[Section~2]{wic} made a particularly small change to
deNeve's 440-point set~\cite{dene}. He kept 429 points and replaced the
other eleven with ten. Each new point was the reflection of an old point
through the midpoint of two others. This exchange gave 439 points.

\begin{theorem}\label{main}
Let $\zeta=\exp(2\pi i/21)$. There is a set $P\subset\frac17\Z[\zeta]$
of 418 distinct points for which $\G=G(P)$ has 2,072 edges and
\[
 \chi(\G)=5,\qquad \chi(\G-v)=4\quad\text{for every }v\in P.
\]
\end{theorem}

Thus $n_5\le418$, a reduction of 21 points from Wicoff's bound.
Why not simply delete 21 points from his set? Wicoff proved that deleting
\emph{any one} of his points leaves a four-colorable graph~\cite[Section~1]{wic}.
The same coloring works after further deletions. Our set therefore cannot
be a subset of his, even after a rigid motion. Theorem~\ref{main} gives
the same deletion property for $\G$, called \emph{vertex-criticality}.
The minimum possible order remains open.

\newpage
\section{Coordinates and the unit-distance test}
Identify the plane with $\mathbb C$. Wicoff writes his coordinates using
$\eta=\exp(2\pi i/42)$~\cite[Section~2]{wic}. We use $\zeta=\exp(2\pi i/21)$.
These choices give the same field, since
\[
 \eta^2=\zeta,\qquad \eta=-\zeta^{11},\qquad
 \mathbb Q(\eta)=\mathbb Q(\zeta).
\]
This also explains the similar polynomials. Negating a primitive 21st
root gives a primitive 42nd root, so $\Phi_{42}(x)=\Phi_{21}(-x)$.
The two descriptions give us the same arithmetic for testing distances.
What changes is the set of points on which we perform the test.

Row $i$ of the array
\texttt{points} in \texttt{data/points.json} gives the twelve integers
$a_{ik}$ defining
\[
 p_i=\frac17\sum_{k=0}^{11}a_{ik}\zeta^k,\qquad 0\le i<418.
\]
The polynomial
$\Phi_{21}(x)=x^{12}-x^{11}+x^9-x^8+x^6-x^4+x^3-x+1$
is the minimal polynomial of $\zeta$. Hence distinct rows give distinct
points. For $i<j$, put $D(x)=\sum_{k=0}^{11}(a_{ik}-a_{jk})x^k$.
To test a distance, multiply the difference by its complex conjugate.
Since $\overline\zeta=\zeta^{20}$ and the denominator is seven, we obtain
\[
 \lvert p_i-p_j\rvert=1
 \quad\Longleftrightarrow\quad
 D(x)D(x^{20})\equiv49\pmod{\Phi_{21}(x)}.
\]
The checker first reduces exponents modulo 21, then divides by the monic
polynomial $\Phi_{21}$. All 418 rows are distinct. Of the $\binom{418}2=
87{,}153$ pairs, exactly 2,072 pass the test. The resulting sorted list
agrees byte for byte with \texttt{data/edges.txt}.

\begin{center}
\includegraphics[width=.68\linewidth]{graph.pdf}
\par\smallskip
\begin{minipage}{.96\linewidth}\small
\refstepcounter{figure}\textbf{Figure \thefigure.} Straight-line drawing
of $\G$ with the supplied five-coloring. Each segment has length one
in the coordinate system of the construction. Crossings do not add vertices.
\end{minipage}
\end{center}

\newpage
\section{Proof of Theorem~\ref{main}}
A proposed coloring is easy to check, one edge at a time. The harder
part is to rule out \emph{every} four-coloring. As in Wicoff's
certificate~\cite{wic}, the file records where to branch, and the
checker reconstructs the available choices. In our case the checker
also solves the remaining search problems at the leaves.

\begin{proof}
Section~2 establishes the geometric assertions. Reading
\texttt{coloring5.txt} in vertex order gives five classes of sizes
89, 91, 84, 74 and 80. Checking all 2,072 edges shows that each has
differently colored endpoints. Thus $\chi(\G)\le5$.

For the opposite inequality, suppose that four colors are available.
Vertices 181, 332 and 387 form a triangle. Permuting color names allows us
to assign them colors 0, 1 and 2 in this order. Each vertex initially has
all four colors available. Whenever a vertex receives a color, remove that
color from every neighbor's domain. A singleton domain forces its unique
color. Repeat until no further assignment is forced or some domain is
empty. Each removal preserves every possible extension of the assignments.

The file \texttt{cert.txt} starts with the ordered triangle and encodes a
tree in preorder. The checker interprets the remaining records as follows.
\begin{description}
\item[\texttt{N v}] Split on vertex $v$. Visit one child for each available
color, in increasing order, restoring the parent state after each child.
\item[\texttt{C}] Check that propagation has produced an empty domain.
\item[\texttt{L k}] Search the residual problem exhaustively. The integer
$k$ is a hint and plays no role in acceptance.
\end{description}
The residual search chooses a vertex with the smallest nonsingleton
domain and tries every remaining color. Each branch fixes a further
vertex, so the search terminates. A complete consistent assignment would
give a four-coloring and cause the checker to reject the refutation.

The replay consumed the entire file. It checked 35,011 splits and 168
immediate contradictions and exhausted all 51,475 residual problems in
161,901,878 search nodes. None admitted a coloring. Induction from the
leaves to the root excludes every four-coloring, proving $\chi(\G)=5$.

Finally, row $v$ of \texttt{criticality\_table.txt} gives a four-coloring
of $\G-v$. Each of the 418 rows passes every surviving edge constraint.
If $\G-v$ admitted three colors, a fourth color at $v$ would color $\G$.
Consequently $\chi(\G-v)=4$ for every $v$.
\end{proof}

\paragraph{A second check of criticality.}
Each of 1,836 assignments in \texttt{edge\_witness.txt} has exactly one
monochromatic edge. Deleting either endpoint removes that conflict.
Together the endpoints cover all 418 vertices. This also certifies
four-colorability after deleting any one vertex.

\newpage
\section{A four-colorable subgroup}
Of the 418 points, 411 lie in a single set that we can color by a
simple parity rule. The rule works even if we include every point
of an infinite additive subgroup. To locate the seven exceptions,
we first assign each point a residue modulo seven.

Put $t=\zeta^3$, $\omega=\zeta^7$, $\mathcal O=\Z[\zeta]=\Z[\omega,t]$
and $M=(1-t)^{-1}\mathcal O$. Here $\zeta=\omega t^5$. Multiplication by
$1-t$ sends each listed point into $\mathcal O$, as checked by reducing
its numerator and testing divisibility by seven. Define
\[
 \rho\left(\frac{a}{1-t}\right)=a\big|_{t=1,\,\omega=2}\pmod7,
 \qquad L=\ker\rho .
\]
The substitutions satisfy $\Phi_7(1)=0$ and $\Phi_3(2)=0$ in $\F_7$.
They define a homomorphism on $\mathcal O$ since the two cyclotomic
relations give a basis of rank $6\cdot2=12$. The additive map $\rho$
is onto since $\rho(1/(1-t))=1$. Thus $[M:L]=7$.

\begin{proposition}
The unit-distance graph on each coset of $L$ admits a four-coloring.
\end{proposition}
\begin{proof}
Write $a=\sum_{j=0}^6 b_jt^j$ with $b_j=x_j+y_j\omega\in\Z[\omega]$.
Subtracting a common coefficient makes $b_0=0$ and gives a unique
representation since $[\mathbb Q(\omega,t):\mathbb Q(\omega)]=6$.
For a unit step $a/(1-t)$ we have $a\bar a=2-t-t^{-1}$. Summing over
the six embeddings fixing $\omega$ gives
\[
 \sum_{i<j}|b_i-b_j|^2
 =7\sum_j|b_j|^2-\left|\sum_j b_j\right|^2=14.
\]
Indeed the six images of $t$ sum to $-1$. For any pair $i,j$, the two
terms involving a third index $k$ contribute at least
$\frac12|b_i-b_j|^2$. Including the pair itself gives
$\frac72|b_i-b_j|^2\le14$. Taking $i=0$ yields
$x_j^2-x_jy_j+y_j^2\le4$, so $|x_j|,|y_j|\le2$.

The finite enumeration in \texttt{lattice.py} tries these coefficient
pairs, pruning partial sums above 14. It tests $a\bar a=2-t-t^{-1}$
by cyclic convolution modulo $t^7-1$ and reduction by $\Phi_7$.
It finds 126 unit steps in $M$, of which 84 satisfy $\rho=0$.
For $a/(1-t)\in L$, take the two parities
\[
 \big(x_1+x_2+y_2+x_3+x_5,\quad y_1+x_2+y_3+y_5\big)\pmod2 .
\]
The checker verifies that all 84 steps have nonzero image. Additivity
therefore gives a proper coloring. Translation colors every coset.
\end{proof}

The checker also enumerates the ordered pairs of linear forms on the
twelve coefficient bits. Exactly 252 pairs avoid zero on all 84 steps.
Each has rank two since the graph contains a unit triangle in
$\mathcal O\subset L$. The six invertible changes of output basis
therefore give $252/6=42$ distinct coloring kernels.

Among the 418 points, the residues $0,3,4,6$ occur 411, 1, 3 and 3 times,
respectively. Exactly 32 edges join different cosets. Thus the 411 points
of residue zero form an explicitly four-colorable induced subgraph.

\newpage
\section{Reproducing the computation}
Download the \href{https://github.com/manyu90/unit-distance-418/releases/tag/v1.0}{G418 verification archive (v1.0)}. After extraction, run \texttt{sh verify.sh} with Python 3.10
or later and a C++17 compiler. This checks the manifest, derives the graph,
verifies the colorings and subgroup calculation, and runs the complete
tree replay. The shorter command \texttt{sh verify.sh quick} omits
four-color exclusion. The archive README gives all optional commands.

\begin{table}[h]
\centering\small
\caption{Checks on the graph reconstructed from the coordinates.}
\medskip
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
Property & Value & Property & Value\\
\midrule
Degree range & 5--26 & Diameter & 5\\
Degeneracy & 6 & Triangles & 462\\
Clique number & 3 & Four-cycles & 2,153\\
Cut vertices & 0 & Diamonds & 18\\
Automorphism group order & 1 & Moser spindles & 0\\
\bottomrule
\end{tabular}
\end{table}

Every four-cycle is a rhombus. The 18 diamonds are the four-cycles with
a unit diagonal, equivalently two equilateral triangles sharing an edge.
Color refinement separates all 418 vertices, so every automorphism fixes
every vertex.

\paragraph{Additional checks of four-color exclusion.}
Three direct backtracking searches starting from disjoint triangles
exhausted their search trees. A separate Boolean encoding uses one
variable per vertex and color, exactly one color per vertex, an exclusion
clause per edge and color, and three fixed triangle colors. Its 11,217
clauses were checked against the graph. For each of 4,096 partial
assignments (cubes), a reverse unit propagation checker verified a
refutation of the formula with that assignment imposed. It also verified
a refutation after adjoining the negations of all cubes to the original
formula. The latter check forces any solution into at least one cube,
and the individual checks exclude every cube. The archive includes
code to regenerate and check the proofs. The proof in Section~3 uses only the
branching certificate for four-color exclusion.

\paragraph{Research contributions.} Abhimanyu Banerjee directed the research. Multiple independent Claude Opus 5.6 agents conducted the research and verified the results. Astra 6.3 performed a second, independent verification.

\end{document}